\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=25mm,vmargin=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,pdftitle={Sharp curvature allowances for calibrated FLRW scale records under dominant energy},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}
\newcommand{\dd}{\mathrm d}
\newcommand{\pos}[1]{\left[#1\right]_+}
\title{Sharp curvature allowances for calibrated FLRW scale records under dominant energy}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\small\texttt{lintao\_mailbox@163.com}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Can two calibrated scale-factor observations exclude a positively curved Einstein cosmology with unknown matter constrained by dominant energy? We derive a uniform lower scale bound from the initial expansion bound and the Einstein equations, then compute the sharp small-curvature allowance for the logarithmic two-tag chord through second order. A short initial stiff-stress layer is strictly more effective than vacuum stress at fixed nonzero allowed initial contraction. Conditioning on a measured scale instead makes vacuum stress exactly optimal at sufficiently small curvature. We give the attained raw-data distance to the Einstein class for an actual local vacuum quadratic-curvature solution, uniformly in the placement of the first tag, and determine the sharp leading optimal placement. The discrimination bounds depend on the physical prior and do not establish the truth of either gravitational law.
\end{abstract}

\section{Physical comparison and results}
Energy conditions impose useful cosmological constraints without fixing a microscopic matter equation of state \cite{CattoenVisser}. Here the observable is not a full Hubble history, but two calibrated samples of the scale factor. A physical comparison class must include all its admitted stress histories, not only vacuum-stress solutions.

Use proper time $t\in[0,T]$, known normalized initial scale $a(0)=a_0>0$, positive Einstein coupling $\kappa_E$, and spatial curvature $K\ge0$ with $q=KT^2/a_0^2\le\nu$. In units with light speed one, the FLRW line element is $-\dd t^2+a(t)^2\gamma_K$. Write
\[
 u=t/T,\quad L(u)=\log[a(Tu)/a_0],\quad h=L'=TH(Tu),\quad
 |h(0)|\le\beta\le\beta_0<1/3 .
\]
The total smooth homogeneous isotropic stress satisfies the dominant energy condition (DEC), $-\rho\le P\le\rho$, including any permitted constant vacuum term. We assume no fixed equation of state, no prescribed sign of the expansion, no uniform derivative bound on the stress, and no whole-path lower scale bound. The unconditional comparison uses raw tags $a(T/2)/a_0$ and $a(T)/a_0$. In the conditional comparison we then allow the first tag $a(\theta T)/a_0$, $0<\theta<1$, with the final time fixed. Define $D=L(1)-2L(1/2)$ and $w(u)=\min(u,1-u)$. For $\beta$ in the stated compact interval put
\begin{align*}
 I(\beta)&=\int_0^1 w(u)e^{2\beta u}\dd u
 =\frac{(e^\beta-1)^2}{4\beta^2},\
 J_\beta(u)&=\int_0^u(u-r)e^{2\beta r}\dd r,\
 A(\beta)&=\int_0^1 w(u)e^{2\beta u}J_\beta(u)\dd u .
\end{align*}
The integral formulas define smooth values at zero, in particular $I(0)=1/4$ and $A(0)=7/192$.

\begin{theorem}\label{global}
Uniformly for $0\le\beta\le\beta_0$ as $\nu\downarrow0$, the allowed Einstein worlds have a common positive scale floor and bounded dimensionless expansion, and
\begin{equation}\label{envelope}
 \sup D=\nu I(\beta)+\nu^2\left[-2A(\beta)+\frac32\beta^2 I'(\beta)^2\right]
             +O_{\beta_0}(\nu^3).
\end{equation}
The maximum to this order within the constant vacuum-stress subclass has second coefficient $-2A(\beta)$. For fixed $\beta>0$ the additional term is strictly positive, attained to the stated order by smooth admissible stresses with an initial stiff phase of duration $\nu I'(\beta)+O(\nu^2)$ in $u$, followed by vacuum stress. At $\beta=0$ the envelope is $\nu/4-7\nu^2/96+O(\nu^3)$. At $\nu=0$ the exact supremum is zero.
\end{theorem}

The global bound is not the strongest bound for an observed record near the normalized flat reference. The conditional comparison below gives an exact allowance and corresponding attained raw error against a local vacuum scalaron alternative. The global second-order coefficient must not be inserted into that conditional comparison as if the observed midpoint imposed no restriction.

\section{Exact control and a uniform scale bound}
The Einstein equations for the stipulated homogeneous geometry are
\begin{equation}\label{einstein}
 \kappa_E\rho=3(H^2+K/a^2),\qquad
 \kappa_E(\rho+P)=2(K/a^2-\dot H).
\end{equation}
Use the nonnegative stress deficit $v=q e^{-2L}-h'$. Equations \eqref{einstein} imply the exact DEC equivalent system
\begin{equation}\label{control}
 L'=h,\qquad h'=q e^{-2L}-v,\qquad
 0\le v\le3(h^2+q e^{-2L}).
\end{equation}
Conversely a smooth solution of \eqref{control} at positive scale defines the admissible stress by $\kappa_E T^2\rho=3(h^2+qe^{-2L})$ and $\kappa_E T^2(\rho+P)=2v$. Direct differentiation yields the homogeneous conservation law $\dot\rho+3H(\rho+P)=0$, also when $h=0$; no division by expansion occurs. Thus this is an actual Einstein stress class, not an arbitrary interpolating acceleration.

For the scale bound take $\beta_1\in(\beta_0,1/3)$ and fixed $B>\beta_1/(1-3\beta_1)+1$. Until a first crossing $-h=B$ we have $L\ge-B$. For $z=-h$ the DEC lower derivative yields $z'\le3z^2+2\nu e^{2B}$. Compare with the scalar equation $z_c'=3z_c^2+2\nu e^{2B}$, $z_c(0)=\beta_1$. At $\nu=0$ its solution $\beta_1/(1-3\beta_1u)$ remains strictly below $B$ throughout $[0,1]$. Continuous ODE dependence and scalar comparison (on the bounded crossing interval) preserve this strict bound for all sufficiently small $\nu$. Thus the first crossing is impossible. We obtain $L\ge-B$, and $h'\le\nu e^{2B}$ yields an upper velocity bound too. In particular $|L|,|h|$ and $v\le V_0$ are uniformly bounded. The same estimates give continuation up to $u=1$ for any smooth feedback construction satisfying \eqref{control}, with constants depending only on $\beta_0$.

Integrating the exact equations gives
\begin{align}
 D&=q\int_0^1 w(u)e^{-2L(u)}\dd u-P_v,\label{chord}\\
 P_v&=\int_0^1 wv\,\dd u\ge0,\qquad
 L(u)=h(0)u+q\int_0^u(u-r)e^{-2L(r)}\dd r-V(u),\label{primitive}\\
 V(u)&=\int_0^u(u-r)v(r)\dd r.
\end{align}
Splitting off two endpoint intervals of length $\epsilon\le1/2$ gives $\int v\le2V_0\epsilon+P_v/\epsilon$. Choose $\epsilon\asymp\sqrt{P_v}$ when small (and $1/2$ otherwise) to deduce $\int v\le C\sqrt{P_v}$. We will use this estimate before expanding in $\nu$.

\section{Sharp global quadratic envelope}
Put $\alpha=-h(0)\in[-\beta,\beta]$ and extend $I,J,A$ by their integral formulas to signed $\alpha$. From \eqref{primitive}, $L(u)\ge-\alpha u-C\sqrt{P_v}$ since $q\ge0$. Hence
\begin{equation}\label{rough}
 D\le qI(\alpha)+Cq\sqrt{P_v}-P_v\le qI(\alpha)+C'q^2.
\end{equation}
The exponential has been bounded linearly in $\sqrt{P_v}$ on its uniformly bounded range. This estimate is essential for restricting the trajectories to which the subsequent Taylor expansion applies.

The constant vacuum-stress solution ($v=0$) at $q=\nu,h(0)=-\beta$ is
\begin{equation}\label{dS}
 e^{L(u)}=\cosh(\omega u)-\beta\sinh(\omega u)/\omega,
 \qquad \omega=\sqrt{\beta^2+\nu},
\end{equation}
with the continuous value at $\omega=0$. Direct differentiation verifies $L''=\nu e^{-2L}$, or equivalently $(e^L)''=(\beta^2+\nu)e^L$ with the Einstein first integral. The scale is positive and the stress is constant with $P=-\rho$. Equation \eqref{primitive} gives $L=-\beta u+O(\nu)$ uniformly and hence $D_{\rm vac}=\nu I(\beta)+O(\nu^2)$.

Restrict attention for the supremum to paths with $D\ge D_{\rm vac}-\nu^3$. Since $q\le\nu$, $I(\alpha)\le I(\beta)$, \eqref{rough} implies $P_v-C\nu\sqrt{P_v}\le C'\nu^2$, whence
\[
 P_v=O(\nu^2),\qquad \int v=O(\nu).
\]
Also $qI(\alpha)\ge\nu I(\beta)-C\nu^2$. The positive $I$ and strictly positive derivative $I'(\alpha)=2\int uw e^{2\alpha u}\dd u$ have uniform positive lower bounds on the compact range. Consequently
\begin{equation}\label{near}
 \nu-q=O(\nu^2),\qquad \beta-\alpha=O(\nu),\qquad
 h=-\beta+O(\nu),\quad L=-\alpha u+O(\nu).
\end{equation}
The last two follow by integration of \eqref{control} and \eqref{primitive}. Thus even endpoint-concentrated admissible stresses cannot evade the expansion basis.

From \eqref{primitive} we now have
\[
 L=-\alpha u+qJ_\alpha(u)-V(u)+O(\nu^2).
\]
Taylor expansion in \eqref{chord}, followed by changing the order of integration in the $V$ term, gives the uniform identity
\begin{align}
 D&=qI(\alpha)-2q^2 A(\alpha)
    +\int_0^1(qK_\alpha(r)-w(r))v(r)\dd r+O(\nu^3),\label{quad}\\
 K_\alpha(r)&=2\int_r^1 w(u)e^{2\alpha u}(u-r)\dd u .\nonumber
\end{align}
The remainder is $O(\nu^3)$ because the exponential remainder is $O(\nu^2)$ and its prefactor is $q\le\nu$. By \eqref{near}, smooth parameter dependence and $\int v=O(\nu)$, replacing $qK_\alpha$ by $\nu K_\beta$ and $q^2 A(\alpha)$ by $\nu^2A(\beta)$ costs $O(\nu^3)$, whereas $qI(\alpha)\le\nu I(\beta)$.

The exact DEC bounds imply $0\le v\le3\beta^2+C\nu$. On $r\in[1/2,1]$, $w(r)=1-r$ and $K_\beta(r)\le C(1-r)^3$, so the kernel $\nu K_\beta-w$ is nonpositive for small $\nu$. On $[0,1/2]$ it can be positive only on $r=O(\nu)$, where $K_\beta(r)=K_\beta(0)+O(r)=I'(\beta)+O(r)$. The positive-part map is 1-Lipschitz; replacing $\nu K_\beta-r$ by $\nu I'(\beta)-r$ on the common $O(\nu)$ support changes its integral by $O(\nu^3)$. Hence
\[
 \int_0^1\pos{\nu K_\beta-w}\dd r=\frac{\nu^2 I'(\beta)^2}{2}
                         +O(\nu^3).
\]
Multiplying by the DEC cap proves the upper in \eqref{envelope}. For $v=0$ and the path \eqref{dS}, \eqref{quad} gives the vacuum coefficient $-2A(\beta)$; the same near-optimal argument shows this is the maximum coefficient across the allowed vacuum subclass. Non-near-optimal paths are below that reference up to $O(\nu^3)$ and cannot spoil the bound.

\paragraph{Physical attainment to second order.}
For $q=\nu,h(0)=-\beta$ let $r_*=\nu I'(\beta)$. Choose smooth $\chi_\nu\in[0,1]$ equal to one on $[0,r_*-\nu^2]$, zero after $r_*+\nu^2$, with transition between. This is possible uniformly since $I'$ is bounded above and below. Solve \eqref{control} with
\[
 v(u)=3(h(u)^2+\nu e^{-2L(u)})\chi_\nu(u).
\]
The smooth nonautonomous equation satisfies DEC and has positive scale on $[0,1]$ by the continuation estimates. Stress is exactly $P=\rho$ on the first layer, exactly $P=-\rho$ after it and smooth in between. Bounded control on support $O(\nu)$ yields $\int v=O(\nu)$, $h=-\beta+O(\nu)$ and $v=(3\beta^2+O(\nu))\chi_\nu$. Applying \eqref{quad} directly with $\alpha=\beta$ gives
\[
 \int (\nu K_\beta-w)v
    =3\beta^2\int_0^{r_*}(r_*-u)\dd u+O(\nu^3)
    =\frac32\beta^2\nu^2 I'(\beta)^2+O(\nu^3).
\]
The $O(\nu^2)$ transition width, $O(\nu)$ cap variation and $O(\nu^2)$ kernel variation on the support all cost at most $O(\nu^3)$. This is a genuine smooth DEC stress, not an assumed discontinuous optimizer. It yields the matching lower, uniformly also at $\beta=0$. At zero $J_0=u^2/2$, $\int w u^2=7/96$. At $\nu=0$, \eqref{chord} yields $D\le0$, attained by flat constant expansion. This proves Theorem~\ref{global}.

\section{Exact conditional envelope for arbitrary first tag}
Fix $0<\theta<1$ and the normalized log observation $p=L(\theta)/\theta$. Define the vacuum scale
\[
 A_{b,q}(u)=\cosh(\omega u)+(b/\omega)\sinh(\omega u),
 \qquad \omega^2=b^2+q.
\]
As in \eqref{dS}, this is a genuine positive constant-stress solution for $q\ge0$. The map $M(\theta,b,q)=\log A_{b,q}(\theta)/\theta$ extends analytically to $\theta=0$ by integration of the log derivative; $M(\theta,b,0)=b$ and $M(0,b,q)=b$. On the compact $\theta\in[0,1]$, its $b$ derivative is uniformly close to one near $b=q=0$. Thus the unique small root $b=b(\theta,p,q)$ with $M=p$ exists with $|b|\le C(|p|+q)$ and uniform bounded $p,q$ derivatives, by the implicit theorem and compactness. Denote the matched vacuum's log scale by $L_0$ and $D_0(\theta,p,q)=L_0(1)-p$. In particular
\begin{equation}\label{vaccompact}
 \|L_0\|_\infty\le C(|p|+q),\qquad
 \|\partial_pL_0\|_\infty+\|\partial_qL_0\|_\infty\le C.
\end{equation}

\begin{theorem}\label{condexact}
Uniformly in $0<\theta<1$ and small $|p|,\nu$, every actual allowed DEC trajectory with normalized observation $p$ satisfies
\[
 D_\theta:=L(1)-p\le D_0(\theta,p,q)\le D_0(\theta,p,\nu).
\]
The first inequality is strict unless $v=0$ identically, the second strict if $q<\nu$. The upper is attained if $|b(\theta,p,\nu)|\le\beta$, in particular under sufficient slack $\beta\ge C(|p|+\nu)$. Uniformly,
\begin{equation}\label{condleading}
 D_0(\theta,p,q)=q(1-\theta)/2+O(q(1-\theta)(|p|+q)).
\end{equation}
For the midpoint, writing $m=L(1/2)$ so $p=2m$, one has the stronger expansion
\begin{equation}\label{midsecond}
 D_0(1/2,2m,q)=q/4-qm/2-q^2/96+O(q(|m|+q)^2).
\end{equation}
\end{theorem}
\begin{proof}
Eliminate the unknown initial slope in \eqref{primitive} using the actual sampled scale, obtaining
\[
 L(u)=pu+\int_0^1G_\theta(u,r)[qe^{-2L(r)}-v(r)]\dd r,
 \quad G_\theta(u,r)=(u-r)_+-\frac u\theta(\theta-r)_+ .
\]
Let $w_\theta(r)=G_\theta(1,r)$, equal to $r(1-\theta)/\theta$ for $r\le\theta$, and $1-r$ otherwise. Thus
\[
 D_\theta=q\int w_\theta e^{-2L}-P_{v,\theta},\qquad
 P_{v,\theta}=\int w_\theta v,\qquad \int w_\theta=(1-\theta)/2.
\]
For $u\ge r$ and $r\le\theta$, $G_\theta=r(u/\theta-1)$; for $u<r\le\theta$ its magnitude is at most $r$. For $r\ge\theta$, $0\le G_\theta\le1-r$. Hence
\[
 |G_\theta|\le K_\theta w_\theta,\quad
 K_\theta=\max(1,\theta/(1-\theta)),\quad
 K_\theta\int w_\theta=\max(\theta,1-\theta)/2\le1/2 .
\]
Subtract the matched vacuum integral equation. The uniform bounds from Section 2 and \eqref{vaccompact} give a uniform exponential Lipschitz constant $C_e$ on both log-scale ranges. With $z=qC_e K_\theta\int w_\theta\le q C_e/2$ and $Z=\|L-L_0\|_\infty$,
\[
 Z\le zZ+K_\theta P_{v,\theta},\qquad
 D_\theta-D_0\le q C_e\left(\int w_\theta\right)Z-P_{v,\theta}
 \le -\frac{1-2z}{1-z}P_{v,\theta}.
\]
For small $q$ take $z\le1/4$; the last bound is at most $-2P_{v,\theta}/3$. This controls all actual smooth stresses, even narrow early or late layers. Equality requires $v=0$ by nonnegativity, continuity and positive interior weight; the difference bound then gives $L=L_0$. In contrast to the unconditional envelope, conditioning the slope exactly weights the hidden stresses by their true chord cost.

By \eqref{vaccompact}, $\partial_q D_0=\int w_\theta e^{-2L_0}(1-2q\partial_q L_0)\ge c(1-\theta)>0$ on the uniform small parameter range, and $\partial_pD_0=O(q(1-\theta))$. At $q=0$, $D_0=0$. This gives the exact maximum at $\nu$ and \eqref{condleading}. Attainment follows from the actual matched constant stress when the initial bound permits it.

At the midpoint, integrating $G_{1/2}$ gives $u^2/2-u/4$, so $L_0=2mu+q(u^2/2-u/4)+O(q(|m|+q))$. In the chord integral use $\int w=1/4$, $\int wu=1/8$, $\int wu^2=7/96$; then $\int w(u^2/2-u/4)=1/192$, yielding \eqref{midsecond}. This coefficient is conditional; it is not the global coefficient at nonzero allowed initial contraction.
\end{proof}

\section{Application to an actual quadratic-curvature vacuum branch}
Consider the spatially flat vacuum action $f(R)=R+\zeta R^2$ with $\zeta>0$, and put $\xi=(6\zeta)^{-1}$ in a fixed compact positive interval. Use the metric equations
\[
 f_R R_{\mu\nu}-\tfrac12 f g_{\mu\nu}
 +(g_{\mu\nu}\Box-\nabla_\mu\nabla_\nu)f_R=0 .
\]
The sign convention is $R=6(\dot H+2H^2)$; the vacuum trace gives $\ddot R+3H\dot R+\xi R=0$. Let $U=\dot R$ and solve
\[
 \dot H=R/6-2H^2,\quad \dot R=U,\quad
 \dot U=-3HU-\xi R,\quad (\log a_*)^{\displaystyle\cdot}=H,
\]
with $a_*(0)=1$, $H(0)=R(0)=0$, $U(0)=s>0$ in a fixed bounded interval of positive values. The $00$ constraint obtained from the actual metric equation is
\[
 C=36\xi H^2+12RH^2-R^2+12HU=0.
\]
The displayed ODE gives $\dot C=-4HC$ identically with $C(0)=0$, hence the $00$ equation holds throughout; isotropy and trace then give all spatial components. This avoids discarding the constraint at the initially zero expansion. Local solutions exist on a uniform short interval by smooth ODE dependence; $f_R>0$ there. Taylor expansion and smooth dependence through the zero solution at $s=0$ give uniformly
\[
 \log a_*(t)=s[t^3/36-\xi t^5/720+O(t^6)].
\]
For example successive trace derivatives give $R=st-\xi st^3/6+O(st^4)$, and integration of $\dot H=R/6-2H^2$ gives the stated coefficients; bounds proportional to $s$ and the corresponding differentiated remainder follow from smooth dependence through the solution at $s=0$. Put $\eta=sT^3$ and write $L_*(u)=\log a_*(Tu)$. Uniformly,
\[
 L_*(u)=\eta u^3/36+O(\eta T^2u^5),\qquad
 L_*'(u)=\eta u^2/12+O(\eta T^2u^4).
\]
Set $x_*=a_*(\theta T)$, $y_*=a_*(T)$, $p_*=L_*(\theta)/\theta$, and $D_*=L_*(1)-p_*$. Differentiating $L_*(u)/u$ and integrating from $\theta$ to $1$ gives
\begin{equation}\label{targettheta}
 p_*=O(\eta),\qquad D_*=\eta(1-\theta^2)/36+O(\eta T^2(1-\theta))>0
\end{equation}
for short $T$, uniformly all $0<\theta<1$. The factor $1-\theta$ in the remainder prevents loss of control for nearly coincident tags.

\section{Attained raw separation and optimal tag placement}
For $x$ with normalized $p=\log x/\theta$ near zero define the vacuum endpoint graph
\[
 F_{q,\theta}(x)=\exp(p+D_0(\theta,p,q)).
\]
Equation \eqref{vaccompact} and the estimate for $\partial_pD_0$ imply uniformly
\begin{equation}\label{rawderiv}
 F_{q,\theta}'(x)=\frac{F_{q,\theta}(x)}{\theta x}(1+\partial_pD_0)
                 =\theta^{-1}(1+O(|p|+q)).
\end{equation}
Let $e_\theta$ be the infimum of max absolute raw scale error of the fixed scalaron tag pair to the Einstein DEC family.

\begin{theorem}\label{raw}
Suppose $\beta\ge C_0(\eta+\nu)$ for sufficiently large fixed $C_0$ and small $\eta+\nu$, with $\nu=O(\eta)$ for the uniform design statement. Then $e_\theta=0$ iff $y_*\le F_{\nu,\theta}(x_*)$. Otherwise it equals the unique small positive root
\begin{equation}\label{rawroot}
 y_*-e=F_{\nu,\theta}(x_*+e).
\end{equation}
The distance is attained by a true vacuum solution. The fixed alternative record can be guaranteed distinguishable with absolute per-tag noise $\delta$ in both hypotheses iff $e_\theta>2\delta$, including non-discrimination at equality.

For the midpoint specifically, the required local curvature satisfies
\[
 q_{\rm req}=4D_*+8m_*D_*+\tfrac23D_*^2+O(\eta^3),
 \qquad m_*=\log a_*(T/2),
\]
with actual alias iff $q_{\rm req}\le\nu$. With $B=y_*-x_*^2-\nu/4-\nu^2/48$ and $c_*=1+2x_*$, the midpoint raw error is
\[
 e_{1/2}=\frac{\sqrt{c_*^2+4[B]_+}-c_*}{2}+O((\eta+\nu)^3).
\]
The exact graph, not an asymptotic coefficient, resolves the equality seam.
\end{theorem}
\begin{proof}
If the target lies at or below the upper graph, $D_*>0$ and strict monotonicity from $D_0(\theta,p_*,0)=0$ yield an exact vacuum match with $q\le\nu$. Its small slope meets the cap. If $g=y_*-F_{\nu,\theta}(x_*)>0$, then $g=O(\eta+\nu)$ uniformly (and $g=O(\eta(1-\theta))$ when $\nu=O(\eta)$). On $0\le e\le2\theta g$ we have $\log(x_*+e)/\theta=p_*+O(g)=O(\eta+\nu)$, so \eqref{rawderiv} is uniform there and the graph derivative is at least $1/(2\theta)$. The difference $y_*-e-F_{\nu,\theta}(x_*+e)$ starts positive and is nonpositive at $2\theta g$, strictly decreasing. The root is attained at $q=\nu$ with slope $O(\eta+\nu)$ by the actual vacuum. Any error smaller than this root forces the rival's normalized first log scale to be near zero (even if $\theta\to0$, since $e\le2\theta g$). Theorem~\ref{condexact} then bounds its endpoint by the graph, contradicting its strictly smaller raw error. Two closed noise balls overlap iff their max-entry distance is at most $2\delta$; here attainment proves the assertion at equality.

At the midpoint, invert \eqref{midsecond} at $D_*$, giving $q_{\rm req}=4D_*+O(\eta^2)$ and then $4D_*=q_{\rm req}-2q_{\rm req}m_*-q_{\rm req}^2/24+O(\eta^3)$, which gives the stated inverse. Also $F_{q,1/2}(x)=x^2+q/4+q^2/48+O(q(|\log x|+q)^2)$ by exponentiating \eqref{midsecond}; the mixed log term cancels in raw scale. The graph root, or the zero-error case, gives $e^2+c_*e=[B]_++O((\eta+\nu)^3)$. Inverting this uniformly increasing map on $e\ge0$ proves the expansion. Its first-order term is the earlier $[D_* -\nu/4]_+/3$ up to $O((\eta+\nu)^2)$.
\end{proof}

\begin{theorem}\label{design}
For $c=18\nu/\eta$ in a fixed compact nonnegative range, and all $0<\theta<1$,
\begin{align}
 e_\theta&=\frac{\eta}{36}f_c(\theta)
            +O(\eta\theta(1-\theta)(T^2+\eta)),\
 f_c(\theta)&=\theta(1-\theta)[1-c/(1+\theta)]_+.
\end{align}
Hence $\sup_\theta e_\theta=(\eta/36)M(c)+O(\eta(T^2+\eta))$, $M(c)=\max_{[0,1]} f_c$. For fixed $0\le c<2$ the unique leading optimal placement $\theta_c$ is the root in $(\max(0,c-1),1)$ of
\[
 (1-2\theta)(1+\theta)^2-c(1-2\theta-\theta^2)=0.
\]
It is $1/2$ for $c=0$, strictly later and increasing for $c>0$. Every sequence optimal to leading order for fixed $c<2$ converges to this point. In the limiting design function as $c\uparrow2$, $1-\theta_c\sim(2-c)/2$, $M(c)\sim(2-c)^2/8$. For fixed $3/2<c<2$ the midpoint is exactly aliased for short enough horizon, but some later first tag separates; fixed $c>2$ gives exact alias for all placements for sufficiently small parameters. No exact assertion at the uncontrolled joint critical seam $c\to2$.
\end{theorem}
\begin{proof}
By \eqref{targettheta}, (\ref{condleading}) and the exponential mean-value theorem at uniformly small $p_*$, under $\nu=O(\eta)$,
\[
 g=(1-\theta)[\eta(1+\theta)/36-\nu/2]
                         +O(\eta(1-\theta)(T^2+\eta)).
\]
For $g>0$ the exact root satisfies $e\le2\theta g$, and (\ref{rawderiv}) holds along the whole root interval. Thus $g=(1+1/\theta)e(1+O(\eta+\nu))$. For $g\le0$ the distance is zero. The positive-part function is 1-Lipschitz; these facts prove the uniform estimate, with the factor $\theta(1-\theta)$ including both endpoint approaches. They also give exact fixed-ratio alias conclusions by the strict signs of the leading bracket, including the uniform negative sign for $c>2$.

Taking the supremum gives $M(c)$. For $c<2$, on the positive interval the logarithm of $f_c$ is
\[
 \log\theta+\log(1-\theta)+\log(1+\theta-c)-\log(1+\theta).
\]
Its second derivative is strictly negative, since $c\ge0$. The function vanishes at the two endpoints of its positive interval, hence the critical root is unique; differentiation gives the stated equation. At $c=0$ the maximum is central, while for $c>0$ either $1/2$ is outside the positive interval or the derivative there is positive. The log derivative strictly increases with $c$ on overlap of the positive intervals, proving monotonicity of the optimal location by strict concavity. Uniform convergence and the unique maximum on the compact interval give convergence of leading-optimal sequences. For $c=2-\epsilon$, write $\theta=1-u$, $0<u<\epsilon$ so $f_c=(1-u)u(\epsilon-u)/(2-u)$. Setting $u=\epsilon z$, the rescaled function converges uniformly on $[0,1]$ to $z(1-z)/2$, with maximum $1/8$ at $z=1/2$. This proves the design-function limit, not a higher-order joint noise/curvature seam assertion.
\end{proof}

\section{Scope}
The result depends on independent calibration, a positive curvature cap, total DEC and initial expansion restriction. Without those matter and velocity restrictions, hidden contraction can enlarge the comparator class; an affine calibration ambiguity or extra recorded derivatives would likewise change it. The early stiff-stress construction is a smooth total Einstein stress, not a proof of realization by a particular fixed microscopic scalar potential. No stress-derivative bound is imposed. The physical alternative is one actual short-time vacuum quadratic-curvature branch, not a characterization of all modified gravity. The unconditional envelope and exact conditional frontier are distinct. The leading placement law optimizes the first of two fixed observations with endpoint T and a specified scalaron amplitude and curvature cap; it does not optimize arbitrary horizons or unknown-target adaptive designs. These are quantitative observation limits conditioned on physical priors, not observational evidence for or against either law.

\paragraph{Reproducibility and disclosure.}
The exact arithmetic diagnostics supplement the analytic proof, including the conditional kernel, vacuum expansions and placement law. This work was developed under the author's direction with extensive assistance from OpenAI ChatGPT in mathematical research, checking, and manuscript preparation.


\begin{thebibliography}{9}
\bibitem{CattoenVisser} C. Catto\"en and M. Visser, Cosmodynamics: energy conditions, Hubble bounds, density bounds, time and distance bounds, \href{https://arxiv.org/abs/0712.1619}{arXiv:0712.1619} (2007).
\end{thebibliography}
\end{document}